\documentclass[11pt]{amsart}
\usepackage[margin=1.05in]{geometry}
\usepackage{amssymb,booktabs,hyperref,enumitem,microtype}
\usepackage[hyphens]{xurl}
\usepackage[T1]{fontenc}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\hypersetup{hidelinks}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\ord}{ord}
\newcommand{\LoThree}{0.07475736}  \newcommand{\PlaThree}{0.073588}
\newcommand{\LoFive}{0.08183368}   \newcommand{\PlaFive}{0.081702}
\newcommand{\LoSix}{0.05775533}    \newcommand{\PlaSix}{0.057118}
\newcommand{\LoSeven}{0.06132869}  \newcommand{\PlaSeven}{0.060297}
\newcommand{\LoTen}{0.05615393}    \newcommand{\PlaTen}{0.056825}

\title[Bounds for the density of $p+b^k$]{Upper and lower bounds for the density of the integers $p+b^k$
for $b=3,5,6,7,10$}
\author{Rustam Salavatov}
\address{SuperDuperAI Corp. (a public benefit corporation), USA}
\urladdr{ORCID: \url{https://orcid.org/0009-0002-1620-1897}}
\date{Version 3, 24 December 2026 (version 2: 14 December 2026)}

\begin{document}
\emergencystretch=3em
\raggedbottom

\begin{abstract}
Let \(A_b\) be the set of all integers \(p+b^k\) with \(p\) prime and \(k\ge0\).
We measure densities among all positive integers.
For \(b=3,5,6,7,10\) we improve our previous upper bounds on the upper
density of \(A_b\) using the same primes. For example, the bound for
\(b=5\) falls from \(0.37274159\) to \(0.37249070\).
We condition on exponent shifts relative to a fixed group of primes.
We extend LaVerdi's gcd criterion to include this group and prove a
converse for survivor counts. For each of the five bases an explicit
witness proves that retaining shifts modulo four on one unit of order
eight strictly improves on scalar averaging. For \(b=6,7\) our runs
retain other units, and there we compare only the computed bounds. We retain the second-moment
lower bounds from the v1.4.0 certificates. They exceed Planitzer's printed values for
\(b=3,5,6,7\). For \(b=10\) his printed value is higher.
\end{abstract}

\maketitle

\section{Results}
For an integer \(b\ge2\) put \(A_b=\{p+b^k:p\text{ prime},\ k=0,1,\ldots\}\).
Write \(\underline d(A)\) and \(\overline d(A)\) for the liminf and
limsup of \(|A\cap[1,N]|/N\), respectively. Romanoff~\cite{Rom34} proved
\(\underline d(A_b)>0\). At the other end, primes dividing \(b\) or
\(b-1\) give the elementary cap
\[
 \overline d(A_b)\le c_b=\varphi(W_b)/W_b,\qquad W_b=\operatorname{rad}(b(b-1)).
\]
For the bases in the order below these caps are \(1/3,2/5,4/15,2/7,4/15\).

\noindent\textbf{Upper bounds.}
The last column gives our new ceilings. In each row \(\overline d(A_b)\)
is strictly less than the displayed paired bound. Version 1 of these bounds was released
as certificates only, in \texttt{romanoff-c45} v1.4.0~\cite{PBKv1}.

The first two columns of bounds quote LaVerdi's project~29~\cite{LaV26b}\footnote{For \(b=6,7,10\), the parity modulus
\(W(b)\) in \cite[\S2]{LaV26b} alone gives the weaker caps \(1/3,3/7,2/5\).
The comparators in \cite[Table~1]{LaV26b} are \(4/15,2/7,4/15\), respectively.
These equal \(\varphi(W)/W\) for \(W=\operatorname{rad}(b(b-1))\),
obtained by also excluding the class one modulo each prime dividing \(b-1\)
(the order-one obstruction in \cite[\S2]{LaV26b}). We quote the certified
figures in his table. His certificates are trusted, unchecked here.}
and our v1.4.0 release. The last two round the
outputs of \texttt{rs/replay.sh} upward to eight decimal places.
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
\(b\)&LaVerdi&v1.4.0&Same units, \(m=12\)&Paired units\\
\midrule
3&0.3332490&0.33321556&0.33318803&0.33318800\\
5&0.3735175&0.37274159&0.37249152&0.37249070\\
6&0.2624690&0.26225350&0.26222183&0.26222067\\
7&0.2847725&0.28465771&0.28460746&0.28460728\\
10&0.2570565&0.25691972&0.25680454&0.25680440\\
\bottomrule
\end{tabular}
\end{center}
The two new columns follow from the profile inequality in
Section~\ref{sec:upper} and the outward rounding in Section~\ref{sec:eval}.
Both runs use the v1.4.0 primes and retain shifts on two units
modulo \(\gcd(d,12)\) for order \(d\). The last column also pairs
some remaining units. A scalar bound covers all omitted base mass.
The margins over v1.4.0 include rounding effects.
We make no claim of optimality or current priority.

\clearpage
\noindent\textbf{Lower bounds.}
Section~\ref{sec:lower} gives the following bounds for the lower density.
We compare them with the values printed in Planitzer's Table~5.1~\cite{Pla15}.
\begin{center}
\begin{tabular}{@{}rccccc@{}}
\toprule
\(b\) & 3 & 5 & 6 & 7 & 10\\
\midrule
\(\underline d(A_b)\ge\) & \LoThree & \LoFive & \LoSix & \LoSeven & \LoTen\\
Planitzer & \PlaThree & \PlaFive & \PlaSix & \PlaSeven & \PlaTen\\
\bottomrule
\end{tabular}
\end{center}
For \(b=10\) our bound is below the printed value. Remark~\ref{rem:pla}
reconstructs the calculation and explains the role of pairs of exponents
in a single surviving residue class.

\paragraph{Changes from the v1.4.0 certificate release.}
Both new columns improve all five upper bounds of~\cite{PBKv1}
using the same primes. In place of scalar averaging on two units,
we condition on their shifts modulo divisors of twelve. The paired
column also groups some of the remaining units in pairs.
Theorems~\ref{th:chain} and~\ref{th:overlap} give the comparison and
the criterion for preserving every count. Corollary~\ref{cor:strict}
gives separate witnesses modulo four. Section~\ref{sec:eval} describes
the evaluation and Section~\ref{sec:checks} the profile tests.
The five lower bounds, their certificates (Table~\ref{tab:low})
and the comparison with Planitzer are unchanged.

\subsection{Prior work} Gugg and Ledoan (unpublished, quoted in~\cite{Pla15}) gave $\underline d(A_3)\ge0.0012596$.
Planitzer~\cite[Theorem~5.1.1]{Pla15} adapted the method of Elsholtz and Schlage-Puchta~\cite{ESP18} (then a 2012 preprint) to a general base, with
residues modulo $b^m-1$, and obtained lower bounds for $\underline d(A_b)$, $b=3,\dots,18$. Madritsch and
Planitzer~\cite{MP15} gave an explicit lower bound in Rieger's number-field version of Romanoff's theorem.
For the rational field it gives a much smaller constant. LaVerdi~\cite{LaV26b}
gave certified upper bounds below $c_b$. For $b=2$ see the bounds listed in~\cite{Tao}.

The upper argument uses Erd\H{o}s' covering method~\cite{Erd50}. For its development
in base two see Habsieger and Roblot~\cite{HR06},
Giraudin~\cite{Giraudin-up}, LaVerdi~\cite{LaV26} and~\cite{Sal26}.
The unit construction and fixed-point averaging of v1.4.0 follow
LaVerdi~\cite{LaV26,LaV26b}.

For upper bounds, separate a fixed group of primes (the \emph{base})
from disjoint groups called \emph{units}. A hit at a prime of order
\(d_i\) excludes an exponent class \(e_i\bmod d_i\).
LaVerdi \cite[\S3]{LaV26b} already uses residue profiles to combine base
groups by CRT. For coupled primes of order \(d\ell\) with
\((d,\ell)=1\), he retains the component modulo \(\ell\) and
averages over the complementary component \cite[\S4.2]{LaV26b}.
Giraudin's averaging lemma~\cite{Giraudin-up} in LaVerdi's translation-orbit
form~\cite[\S4.3]{LaV26b} averages simultaneous translations of the hits within
a unit. The resulting survival fraction is independent of the base
exponent. In the proposition following that lemma LaVerdi observes that, for the
hit indices \(H\), the size of the union of excluded classes depends
on each \(e_i\) only modulo
\(\lcm_{j\in H\setminus\{i\}}\gcd(d_i,d_j)\).
He also gives the mixed-pair formula used below.

Our \(C_{45}\) work \cite[\S2.2]{C45paper} (S2026c in~\cite{Tao}) retained the shift relative to
the base profile modulo four for \(b=2\). Here we order the conditional
bounds by divisibility of the retained shifts, for any \(b\) and
any profile modulus dividing the full period. We include overlaps
with the fixed base and prove necessity for uniform preservation of
counts with actual prime hits. We give five strictness witnesses and
two improved numerical bounds per base. The paired column applies
Giraudin's averaging lemma in LaVerdi's translation-orbit form
\cite{Giraudin-up,LaV26b} to regrouped units.

\paragraph{Notation.}
Symbols are local to each section. In the strictness proof \(y\)
is a fraction, whereas in Section~\ref{sec:eval} it is the numerator
of an effective count. Section~\ref{sec:lower} defines \(f,P,l,\theta,L\)
independently of the upper argument. The symbols \(B(g)\), \(B\)
and \(B_g\) denote an averaged upper bound, a rounded prefix sum
and a series in the lower bound, respectively.

\section{The upper bound}\label{sec:upper}

\subsection{The profile inequality}
A scalar average records how many exponents survive. A profile also
records where they survive. If a unit excludes mostly residues where
the base has few survivors, translating that unit can change the count
substantially. We average only over translations with prescribed residues.

Write \(W=W_b\) and \(c=c_b\).
Partition a finite set of primes outside \(W\) into a base
\(\mathcal P_0\) and units \(\mathcal P_1,\ldots,\mathcal P_n\).
Write \(M_i=\prod_{q\in\mathcal P_i}q\), \(M=\prod_iM_i\).
Take \(D_i>0\) divisible by every \(\ord_q b\) in part \(i\),
\(T_0=D_0\), \(T=\lcm_i D_i\). Empty products and empty least
common multiples are one. Set
\[
 \kappa=\frac{M}{\varphi(M)T\log b},\qquad f(x)=\min(c,\kappa x).
\]
For uniform \(a\bmod M\) write \(a_i=a\bmod M_i\). Use the sets
\[
 R=\{r\bmod T:(a_0-b^r,M_0)=1\},\qquad
 E_u=\{x\bmod D_u:(a_u-b^x,M_u)>1\}\quad(1\le u\le n).
\]
Here parentheses denote gcd. All exponent sets are extended periodically.
Set
\[
X(t)=\sum_{r\in R}\prod_{u=1}^n\ind_{r-t_u\notin E_u},\qquad \nu(a)=X(0).
\]

Choose \(m\mid T\) and \(g_u\mid\gcd(D_u,m)\). Independently of \(a\)
draw independent uniform \(t_u\bmod D_u\), and set \(z_u=t_u\bmod g_u\).
Define
\begin{align*}
 P_s&=\#\{r\in R:r\equiv s\pmod m\},\\
 V_u(s,z_u)&=1-\frac{g_u}{D_u}
       \#\{x\in E_u:x\equiv s-z_u\pmod {g_u}\},\\
 Y_g&=\sum_{s\bmod m}P_s\prod_{u=1}^n V_u(s,z_u),
 &B(g)&=\E f(Y_g).
\end{align*}
Equivalently sum over \(r\in R\) with \(s=r\bmod m\). For fixed
\(g\), any common multiple \(m\mid T\) of the \(g_u\) gives the same sum.

\begin{theorem}\label{th:chain}
The profile sum \(Y_g\) equals \(\E[X(t)\mid a,z]\) exactly.
If \(h_u\mid g_u\) for every unit, then
\[
 \overline d(A_b)\le \E f(\nu(a))\le B(g)\le B(h)\le
 B(\mathbf 1)=
 \E f\left(|R|\prod_u(1-|E_u|/D_u)\right).
\]
The finite comparisons starting at \(\E f(\nu(a))\) hold for
any finite real-valued concave function on \([0,T]\).
\end{theorem}

\begin{proof}
As in \cite[\S2]{LaV26b} with the cap of~\cite{PBKv1}, discard \(k=0\) and
\(p\mid MW\), contributing at most \(\pi(N)+O_{M,W,b}(\log N)=o(N)\)
integers. A representation avoids zero modulo each prime dividing
\(b\) and one modulo each prime dividing \(b-1\). Thus exactly
\(\varphi(W)\) classes modulo \(W\) pass these tests. By the Chinese
remainder theorem (CRT), each \(a\bmod M\) has at most
\(cN/M+O_W(1)\) candidates.

Each of its \(\nu(a)\) surviving exponent classes contributes at most
\(\log N/(T\log b)+O(1)\) exponents. For each, the prime number
theorem in fixed progressions bounds the primes up to \(N\) in the
reduced class \(a-b^k\bmod M\) by \((1+o(1))N/(\varphi(M)\log N)\).
Hence at most \((N/M)(\kappa\nu(a)+o(1))\) representations occur.
Take the smaller bound, sum over \(a\), divide by \(N\) and take
the limsup.

By CRT the \(a_i\) are independent and uniform. Multiplying \(a_u\)
by \(b^{t_u}\) permutes residues and translates \(E_u\) by \(t_u\).
Thus \(X(t)\) has the law of \(\nu(a)\). Given \(a,z\), the shifts
are independent and uniform on their lifts. At each \(r\equiv s\bmod m\),
\(r-t_u\) visits every lift of \(s-z_u\bmod g_u\) once. The chance
of missing \(E_u\) is \(V_u(s,z_u)\). Multiply and sum to get \(Y_g\).
Averaging over \(z\) with its residues modulo \(h\) fixed gives
\(Y_h\) by the tower property. Conditional Jensen proves the chain.
\end{proof}

At \(g=\mathbf1\) this recovers the unit averaging of
Giraudin~\cite{Giraudin-up} and LaVerdi~\cite[\S4.3]{LaV26b}.
Retaining just one coprime component of a single hit gives
LaVerdi's partial average~\cite[\S4.2]{LaV26b}.
For \(m\mid T_0\) we may count survivors modulo
\(T_0\) instead of \(T\) by dividing \(P_s\) by \(T/T_0\) and
multiplying \(\kappa\) by the same factor.

\subsection{The lossless modulus}
The sufficiency argument is the CRT dependence in \cite[\S4.3]{LaV26b}
with the base included as a part of shift zero. We ask when the
retained residues suffice \emph{uniformly} over all configurations.
\begin{theorem}\label{th:overlap}
Define
\[
 L_u=\lcm_{0\le i\le n,\ i\ne u}D_i,\quad
 G_u=\gcd(D_u,L_u),\qquad
 m_*=\lcm_{0\le i<j\le n}\gcd(D_i,D_j).
\]
Keeping \(g_u=G_u\) gives \(Y_g=X(t)\) pointwise. The smallest
common profile modulus implementing these residues is \(m_*\), with
\(\gcd(D_u,m_*)=G_u\).
If each \(D_i\) is the lcm of the orders in its part, then
\(Y_g=X(t)\) for every \(a,t\) if and only if \(G_u\mid g_u\)
for all \(u\). The same equivalence holds for arbitrary periods
when equality is required for every choice of periodic excluded
sets and every shift.
\end{theorem}

\begin{proof}
Changing \(t_u\) by any multiple \(\delta\) of \(G_u\)
preserves the count. CRT gives \(v\equiv0\bmod L_u\) with
\(v\equiv\delta\bmod D_u\). Translation by \(v\) compensates for
this change and fixes every other test, including the base. Thus
\(X\) is constant on each fiber when \(G_u\mid g_u\) for all units.
This works for arbitrary periodic sets. By prime valuations,
\(G_u=\lcm_{i\ne u}\gcd(D_i,D_u)\), so \(\lcm_{u\ge1}G_u=m_*\).
Every pairwise gcd divides \(L_u\), giving \(\gcd(D_u,m_*)=G_u\).

Conversely, if \(G_u\nmid g_u\), some prime power dividing \(D_u,D_i\)
for \(i\ne u\) fails to divide \(g_u\). For exact order lcms choose
one prime in each of these parts whose order contains that power.
Call the orders \(d,e\). Set \(a=1\) at those primes and zero at all
others by CRT. The only exclusions at zero shifts are the classes zero
modulo \(d,e\), whose intersection has size \(T/\lcm(d,e)\).
Changing only \(t_u\) to \(g_u\) makes them disjoint since
\(\gcd(d,e)\nmid g_u\). This changes \(X\) inside one fiber, even
for \(i=0\). For arbitrary sets take these exclusions with
\(d=D_u,e=D_i\).
\end{proof}

For instance, with \(b=2\), base prime \(7\) and sole unit prime
\(73\), the periods are \(3,9\). For \(a=1\) the base removes the
multiples of three. Unit shifts \(0,1,3\) give counts \(6,5,6\)
modulo nine. Thus the base alone can force \(m_*=3\).
The criterion concerns counts. The cap can hide their variation.

\subsection{Strictness on the five published partitions}

\begin{lemma}\label{lem:strict}
Let \(h_u\mid g_u\) for every unit. For the capped \(f\),
\(B(g)<B(h)\) if and only if on some
positive-probability fiber of \((a,t\bmod h)\) the finer means
\(Y_g\) take values strictly on both sides of \(c/\kappa\).
\end{lemma}
\begin{proof}
On a fixed fiber let \(U=\kappa Y_g-c\) and write \(U_+,U_-\)
for its positive and negative parts, both nonnegative. From
\(f(Y_g)=c-U_-\), the coarse payoff minus the mean fine payoff
is \(\E U_- - (\E U)_-=\min(\E U_-,\E U_+)\), with expectations
on that fiber. Average this nonnegative difference.
\end{proof}

\begin{corollary}\label{cor:strict}
For each of the five partitions of v1.4.0~\cite{PBKv1}, retaining modulo four
on just the unit containing the prime \(q\) below strictly improves
the exact scalar average \(B(\mathbf 1)\). In particular this holds
with \(g_u=\gcd(4,D_u)\) on every unit.
\end{corollary}
\begin{proof}
The selected primes are exactly those below \(10^6\) outside \(W\).
All prime divisors of \(W\) here are below that cutoff. The critical
surviving fraction is therefore
\[
 \theta_b=\frac{c}{\kappa T}=\log b
 \prod_{p<10^6,\ p\ {\rm prime}}(1-1/p).
\]
In the next table \((p,j)\) means \(a=b^j\bmod p\) at a base
prime. Set \(a=1\bmod q\) at the specified additional prime and
\(a=0\) at every unlisted selected prime. The entries are simultaneous
CRT conditions with positive probability. The last column gives the
base survivors in a period \(l\) of the active base tests.
\begin{center}
\small
\begin{tabular}{rrlrl}
\toprule
\(b\)&\(q\)&Base hits \((p,j)\)& \(l\)& Survivors\\
\midrule
3&41&\((13,0),(5,0),(7,1),(757,8),(73,10),(19,11),(37,5)\)&36&\(2,14\)\\
5&313&\((3,0),(31,1),(13,3),(7,3)\)&12&\(5\)\\
6&1297&\((7,0),(43,2),(37,3),(31,3)\)&12&\(1\)\\
7&1201&\((19,0),(5,3),(43,4),(37,8),(1063,7),(13,2),(181,8)\)&36&\(1,5,13,29\)\\
10&73&\((11,0),(37,2),(101,3)\)&12&\(1,9\)\\
\bottomrule
\end{tabular}
\end{center}
For a direct check remove \(j\bmod\ord_p b\) from \(0,\ldots,l-1\)
for each pair. In each row \(b^4=-1\bmod q\), so the additional
order is eight. All the base survivors are in one class modulo four.
With \(y=|R|/T\), the retained conditional fraction \(Y_g/T\)
is \(y/2\) on the matching shift class and \(y\) on the other three.
The proof uses only two facts about the partition: every prime \(p\) in the
third column lies in \(\mathcal P_0\), and \(q\notin\mathcal P_0\).
Both can be read off the base lists in Section~\ref{sec:eval}.
Indeed, the only active unit hit is one class modulo eight. Among
lifts of a matching shift modulo four exactly half hit. Other
primes in that unit have empty hit sets.

\begin{center}
\begin{tabular}{rccc}
\toprule
\(b\)&\(y/2\)& Enclosure of \(\theta_b\)&\(y\)\\
\midrule
3&\(1/36\)&\((0.04464563,0.04464564)\)&\(1/18\)\\
5&\(1/24\)&\((0.06540467,0.06540468)\)&\(1/12\)\\
6&\(1/24\)&\((0.07281389,0.07281390)\)&\(1/12\)\\
7&\(1/18\)&\((0.07907830,0.07907831)\)&\(1/9\)\\
10&\(1/12\)&\((0.09357293,0.09357294)\)&\(1/6\)\\
\bottomrule
\end{tabular}
\end{center}
Here is a reproducible integer verification of the enclosures
(\texttt{witness.rs}). With \(x=(b-1)/(b+1)\), integration of the
geometric series for \(2/(1-x^2)\) from zero to \(x\) gives
\[
 0\le \log b-2\sum_{j=0}^{99}\frac{x^{2j+1}}{2j+1}
 \le \frac{2x^{201}}{201(1-x^2)} .
\]
At scale \(10^{15}\) round each division down for the lower
endpoint and up for the upper. Start with \(x\), multiply by the
exact rational \(x^2\) at each step and add the tail only to the
upper endpoint. Multiply by \((p-1)/p\) for each sieved prime below
\(10^6\) with the same rounding. Positivity preserves enclosure.
Now \(y/2<\theta_b<y\) in every row, so Lemma~\ref{lem:strict}
and Theorem~\ref{th:chain} apply.
\end{proof}

Each specified \(a\) has weight \(1/M\). This proves strictness
without explaining the decimal gains. For \(b=6,7\) the runs below
retain different units from those in the witnesses. For these bases
the paired replay gives the following comparisons at the same
\(K=14\), from \texttt{scalar\_up}, the bound
\(c\bigl(1-\sum_v n_vC(v)/M_0\bigr)\) of Section~\ref{sec:eval} for the
paired partition with both shifts averaged out, to \texttt{upper},
which also subtracts the profile term, respectively:
\[
 0.262252375906 > 0.262220664927,\qquad
 0.284657547874 > 0.284607275796 .
\]
These are strict improvements in the computed upper bounds.
Comparing two outward bounds alone cannot prove strictness for
the corresponding exact expectations.

\section{How the ceilings are computed}\label{sec:eval}
\paragraph{Parameters and controls.}
The first four columns below give the controls in \texttt{check.py},
with both decimal columns rounded up. The binary row recombines
the S2026c certificate~\cite{Sal26}. The other rows use scalar averaging (\(m=1\)) in~\cite{PBKv1}.
The last columns specify the new runs. Each listed order selects a
unique unit. The limit counts pairs of base profiles per join, in
millions. The final column counts disjoint pairs of scalar units.
\begin{center}
\small
\begin{tabular}{rrrrcrr}
\toprule
\(b\)&\(T_0\)&Control (12 places)&Ceiling&Orders&Limit&Pairs\\
\midrule
2&65520&0.489261643730&0.48926165&---&---&---\\
3&720720&0.333215553623&0.33321556&\(8,42\)&3&56\\
5&720720&0.372741584097&0.37274159&\(8,42\)&3&53\\
6&65520&0.262253497926&0.26225350&\(40,60\)&2&49\\
7&720720&0.284657708502&0.28465771&\(24,40\)&3&50\\
10&720720&0.256919714557&0.25691972&\(8,21\)&3&46\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Unit laws.}
The five fixed groups have \(23,25,21,24,24\) primes in table order:
{\small\begin{align*}
\mathcal P_0(3)=\{&5,7,11,13,17,19,23,29,31,37,53,61,\\
&67,73,97,193,271,547,757,1093,1181,4561,16493\},\\
\mathcal P_0(5)=\{&3,7,11,13,17,19,23,29,31,37,41,53,61,\\
&67,71,181,449,521,601,829,5167,5227,11489,19531,38923\},\\
\mathcal P_0(6)=\{&7,11,13,17,19,29,31,37,43,53,61,\\
&73,97,101,197,241,311,313,421,541,5953\},\\
\mathcal P_0(7)=\{&5,11,13,17,19,23,29,31,37,43,53,61,113,\\
&157,181,191,281,911,1063,1123,2801,4733,117307,169553\},\\
\mathcal P_0(10)=\{&7,11,13,17,19,23,29,31,37,41,53,61,79,\\
&89,101,211,239,241,271,281,859,4649,9901,52579\}.
\end{align*}}
Group the other primes below \(10^6\) outside \(W\) by order \(d\).
If \(d\) is prime and \(d\nmid T_0\), keep the whole group as one unit.
Otherwise, for \(d\le200\) split the primes in increasing order into
consecutive groups of three, allowing a shorter last group. For larger
orders in this remaining case use singletons.

Use Theorem~\ref{th:chain} with \(m=12\mid T_0\), \(g_u=\gcd(D_u,12)\)
for the two selected units and \(g_u=1\) elsewhere. Within each
original unit all primes have the same order \(d\). At a prime \(q\)
there are \(q-d\) inactive residues and one choice for each hit
class. Given \(k\) occupied classes, the next prime leaves \(k\)
unchanged in \(q-d+k\) ways and increases it in \(d-k\) ways.
By symmetry the \(k\)-set is uniform. For a selected unit with
\(g=\gcd(d,12)\), the translated class counts \(j_s\) modulo \(g\)
therefore have probabilities
\[
 \frac{\prod_{s\bmod g}\binom{d/g}{j_s}}{\binom d k},
 \qquad \sum_s j_s=k .
\]
Repeat \(1-gj_s/d\) to twelve coordinates and take the independent
product for the two units. The scalar version uses \(1-k/d\).

\paragraph{Paired units.}
The paired calculation applies Giraudin's averaging lemma in LaVerdi's
translation-orbit form~\cite{Giraudin-up,LaV26b} to the union of two units,
with a further Jensen average in some cases. Greedily match
remaining units of orders \(d,e\le200\) with \(r=\gcd(d,e)>1\),
ranking by the single-hit contribution to variance.
When each occupies one class, the relative difference modulo \(r\)
indexes the orbits of these two classes. It is uniform, so CRT gives the mixed-pair
formula of \cite[\S4.3]{LaV26b}, even if several hits coincide on either side.
The classes meet with probability \(1/r\), adding \(r/(de)\)
to the disjoint survival fraction \(1-1/d-1/e\).
For other counts \(i,j\), average also over relative position.
Independent translations leave each exponent alive with probability
\((1-i/d)(1-j/e)\), so replacing the joint fraction by this mean
gives an upper bound by concavity. Thus the paired result bounds
\(B(g)\) for the regrouped partition. Each prime occurs once.

\paragraph{Base profiles.}
Count excluded sets in each group by adjoining primes successively.
At prime \(q\) of order \(d\), each hit has weight one and
inactivity has weight \(q-d\).
Write \(P\) now for counts modulo \(T_0\), \(v=\sum_s P_s\).
The base primes are joined in groups chosen so that each of
\(8,9,5,7,11,13\) divides the period of at most one group, and no larger
prime divides a period. Hence, starting at period \(U=12\),
each new base group of period \(t\) satisfies
\(\gcd(t,U)=\gcd(t,12)\) in any order of joins; the replay checks this. Given \(s\bmod12\), CRT thus
pairs every compatible choice of survivors in exactly one class
modulo \(\lcm(t,U)\). Repeat the group's counts modulo \(\gcd(t,12)\)
to twelve coordinates, multiply coordinatewise and update \(U\).

All 48 permutations \(s\mapsto us+j\), \(\gcd(u,12)=1\), preserve
the laws of the remaining groups and selected unit vectors. Indeed,
lift \(u\) to a unit modulo \(T\) by imposing residue one at prime
divisors outside 12. The induced permutation of hit classes preserves
their probabilities and fixes the inactive outcome. Hence one may use
one representative per partial orbit and expand the next independent
group uniformly over each of its orbits. At each join keep at most
the indicated number of heaviest pairs before combining equal orbits.
Discarding terms and rounding probabilities down give by induction
retained masses \(p_P\) bounded by the true orbit masses.
There is no renormalization.

\paragraph{Accounting for omitted mass.}
In the normalization modulo \(T_0\), use \(f\) with slope
\(\kappa T/T_0\), as after Theorem~\ref{th:chain}.
For a fixed profile \(P\) let \(D(P)=1-\E[f(Y_g)\mid P]/c\). Compute lower
bounds \(J(P)\) using the two shifts and \(C(v)\) after averaging
them out. Both bound \(D(P)\) from below by Theorem~\ref{th:chain}
at fixed base. If \(n_v\) counts base residues with total \(v\), then
\[
 B(g)\le c\left(1-\sum_v\frac{n_v}{M_0}C(v)
                -\sum_P p_P\bigl(J(P)-C(\textstyle\sum_s P_s)\bigr)_+
         \right).
\]
Indeed the first sum covers the entire base law and the second uses
only nonnegative improvements on retained mass. The program also
checks \(\sum_{P:\sum_sP_s=v}p_P\le n_v/M_0\) in every bin.

\paragraph{Outward rounding.}
Both estimates use exact integer dot products. Write \(y/L\) for the
effective count after the two units, \(L\) the product of their orders,
and \(H\) for the remaining scalar product. The deficit is
\((1-Hy/(L\tau))_+\) with \(\tau=T_0\theta_b\).
Compute a lower endpoint \(\tau_0\) by flooring the 100-term series
and prime product above at scale \(10^{26}\), then flooring \(T_0\)
times that result at scale \(2^{38}\). This decreases the deficit.
At scale \(F=2^{62}\) round masses down and scalar products up.
Missing unit mass contributes zero deficit. In each scalar product
cell replace the values by their weighted mean rounded up, using
\(K=14\) bits for grouping (\(17\) in the scalar controls). This
is safe even conditional on future factors since the deficit is
convex and decreasing in the product.

For any prefix of the sorted atoms \((h_i/F,w_i/F)\) (value, mass),
write \(A=\sum w_i\) and \(B=\lceil\sum w_i h_i/F\rceil\).
The resulting lower bound on the deficit in units of \(1/F\) is
\((A-\lceil B/(L\tau_0)\rceil y)_+\).
The sum of positive parts dominates the positive part of any partial
sum. The nearest integer \(v'\) to \(y/L\) only selects the
prefix \(h_i v'\le F\tau_0\).
Saturation on slope-product overflow yields zero since \(A\le F\).
In the prefix test the operands satisfy \(h_i\le F\) and \(v'\le T_0\le720720<2^{20}\),
so \(h_i v'2^{38}<2^{120}\). Also \(B\le F\), hence
\(B2^{38}\le 2^{100}\). Each fixed-point weighted sum has total
weight at most \(F\) and values at most \(F\), giving the bound
\(F^2=2^{124}\). The evaluator checks \(h_i\le F\) and
\(FT_0<2^{120-38}\) before the prefix test. The bound on \(B\)
follows from the checked prefix sum \(\sum w_i h_i\le F^2\).
Release builds enable overflow checks. Histogram sums and final
ceiling divisions use arbitrary precision. For each of the ten runs,
the upper estimate rounded up to twelve decimal places is strictly
below the corresponding eight-place ceiling in Section~1. This
justifies the strict inequalities even after rounding. The ten estimates are
\begin{center}\small
\begin{tabular}{rrr}
\toprule
\(b\)&Same units, \(m=12\)&Paired units\\
\midrule
3&0.333188025234&0.333187995270\\
5&0.372491518060&0.372490695114\\
6&0.262221820460&0.262220664927\\
7&0.284607459669&0.284607275796\\
10&0.256804533592&0.256804392222\\
\bottomrule
\end{tabular}
\end{center}

\section{The lower bound}\label{sec:lower}

\subsection{The inequality}
Let $l$ be an odd squarefree integer coprime to $b$ (primes dividing $b-1$ are allowed; they have order $1$),
$P=\ord_lb$, and for $k\bmod l$ let $U_k=\{a\bmod P:\gcd(b^a-k,l)=1\}$, $s_k=|U_k|$ and
$S_{k,g}=\#\{(a,a')\in U_k^2:a\equiv a'\ (g)\}$. We count representations $n=p+b^a$ with $a\ge1$ only, which can
only lower the bound. Let $r(n)$ be their number, $L=\lfloor\log_bN\rfloor$. Applying the prime number theorem in
progressions to $a\le L-\lceil\log_bL\rceil$ and the trivial bound $\pi(N)$ to the remaining $O(\log L)$ exponents,
\[
\frac1N\sum_{\substack{n\le N\\ n\equiv k\,(l)}}r(n)\to\frac{s_k}{P\varphi(l)\log b}.
\]
For the pairs, $h=b^{a'}-b^a$ is even for every $b$, every odd prime $p\mid b$ divides $h$ (both exponents are
$\ge1$) and not $l$, and an odd prime $p\nmid lb$ divides $h$ if and only if $\ord_pb\mid a'-a$. So the odd part
of the singular series of $h$, with the primes of $l$ removed, is $F_b\,S'(h)$ with
$S'(h)=\sum f(m)$ over the squarefree $m$ with $(m,2lb)=1$ and $o_m\mid a'-a$ (notation below). We use the upper
bound of Elsholtz and Schlage-Puchta~\cite{ESP18} for prime pairs $(p,p+h)$ in a class modulo $l$, with the
Selberg constant $8$ and the twin-prime constant $C_0=\prod_{p>2}(1-(p-1)^{-2})$; we use
$C_0<0.66016181584686958$ (the decimal expansion is~\cite{OEIS-twin}). The average of $S'(h)$ over the pairs
$a\equiv r_1$, $a'\equiv r_2\pmod P$ is Tomar's Lemma~3.2~\cite{Tomar} with these modifications: for fixed $m$
the conditions $a'-a\equiv r_2-r_1\pmod P$ and $o_m\mid a'-a$ are compatible only if $\gcd(o_m,P)\mid r_2-r_1$,
and then fix $a'$ modulo $\operatorname{lcm}(P,o_m)$, which gives the main term with $g_m/o_m$,
$g_m=\gcd(o_m,P)$; the error is at most $(L/P+1)\sum_{o_m<L}f(m)$, and since the odd primes of order below $L$
divide $M_L=\prod_{t<L}(b^t-1)$,
$\sum_{o_m<L}f(m)\le\prod_{p\mid M_L,\,p\text{ odd}}\frac{p-1}{p-2}\le C_0^{-1}\frac{M_L}{\varphi(M_L)}\ll\log L$,
so the error is $O(L\log L)=o(L^2)$, and after the factor $N/\log^2N$ of the prime-pair bound it contributes
$o(N)$. Here $1\le a\ne a'\le L$ (the term $r(r-1)$ has no diagonal), and the pair bound is applied with $(8+\varepsilon)$,
uniformly in $h$, after which $\varepsilon\to0$. Pairs with $a$ or $a'$ outside $U_k$ modulo $P$ force a prime of $l$
to be the prime $p$, so they contribute $O(L^2)=o(N)$. Together
\[
\limsup_{N\to\infty}\frac1N\sum_{\substack{n\le N\\ n\equiv k\,(l)}}r(n)(r(n)-1)
\le\frac{8C_0F_b}{\varphi(l)P^2\log^2b}\prod_{q\mid l}\frac{q-1}{q-2}\;\mathcal Q_k,
\qquad F_b=\prod_{\substack{p\mid b\\ p\text{ odd}}}\frac{p-1}{p-2},
\]
with $\mathcal Q_k=\sum_{g\mid P}B_gS_{k,g}$ and
\[
B_g=\sum_{\substack{m\text{ odd squarefree},\ (m,lb)=1\\ \gcd(o_m,P)=g}}\frac{g\,f(m)}{o_m},\qquad
o_m=\ord_mb,\quad f(m)=\prod_{p\mid m}\frac{1}{p-2},\quad o_1=f(1)=1.
\]
Here $F_3=F_6=2$, $F_5=F_{10}=4/3$, $F_7=6/5$; a prime dividing both $b-1$ and $l$ enters the product over $q\mid l$
once and is excluded from $m$. The integer inequality $\mathbf1_{r>0}\ge\frac{2r}{j+1}-\frac{r(r-1)}{j(j+1)}$, for
any integer $j\ge1$ chosen per class, then gives
\begin{equation}\label{eq:low}
\underline d(A_b)\ge\frac{1}{l\log b}\sum_{k}\Bigl[\frac{2}{j_k+1}\cdot\frac{P_{\rm lin}\,s_k}{P}
-\frac{1}{j_k(j_k+1)}\cdot\frac{8C_0F_bP_{\rm quad}}{\log b}\cdot\frac{\mathcal Q_k}{P^2}\Bigr],
\end{equation}
with $P_{\rm lin}=\prod_{q\mid l}q/(q-1)$ and $P_{\rm quad}=\prod_{q\mid l}q/(q-2)$. This is Tomar's
form~\cite[Proposition~4.2]{Tomar} of the inequality of Pintz~\cite{Pin06} and Elsholtz and
Schlage-Puchta~\cite{ESP18}, with $\log2$ replaced by $\log b$ and the extra factor $F_b$; Planitzer's base-$g$
version~\cite[\S5.1]{Pla15} has the same moments and the same factor (his $C_2(l,g)$). We re-derived them for
the exponents $a\ge1$ used here. The $j_k$ are chosen in
floating point; any choice is valid. The bound is then evaluated in exact rational arithmetic: inside the
brackets $\log b$ is replaced by a rational lower bound and $C_0$ by the upper bound above, which can only lower the
bracketed sum; the sum is checked to be positive, and only then is the outer $1/\log b$ replaced by its value at a
rational upper bound for $\log b$. The numbers $B_g$ enter as upper bounds: the dynamic program of the next
subsection enumerates its states exactly but accumulates their weights in floating point rounded upward.

\subsection{The tail of the \texorpdfstring{base-$b$ analogue of $R_0$}{base-b analogue of R0}}
Let $\mathcal D_b$ be the odd squarefree $m$ coprime to $b$, $\mathcal D_{lb}\subseteq\mathcal D_b$ those coprime to
$lb$, and $\mathcal C\subseteq\mathcal D_b$ the products of primes $q<10^6$ with $\ord_qb\le300$ whose order lcm
is at most $3\cdot10^5$. The dynamic program
over lcm values bounds the contribution of $\mathcal C\cap\mathcal D_{lb}$ to each $B_g$ from above, and that of
$\mathcal C$ to $R_0(b)$ from below by $R_{\mathcal C}^{\rm lo}$, accumulated separately
over the same exact states with weights rounded downward. The branches it stops (lcm above $3\cdot10^5$) are
not in $\mathcal C$, so $\theta$ covers them; a bound for their total,
$\frac{\Delta P}{3\cdot10^5}\prod_{q}(1+f(q))$ over the tracked primes $q\nmid l$, with $\Delta$ the stopped mass,
is added to $B_1$ as well, which only lowers the bound. With
\[
R_0(b)=\sum_{m\in\mathcal D_b}\frac{f(m)}{\ord_mb},\qquad
\sum_{m\in\mathcal D_{lb}\setminus\mathcal C}\frac{f(m)}{o_m}\le\sum_{m\in\mathcal D_b\setminus\mathcal C}\frac{f(m)}{o_m}
\le R_0(b)^{\rm up}-R_{\mathcal C}^{\rm lo}=:\theta,
\]
the untracked part of $\mathcal Q_k$ is $\sum_{g\mid P}g\alpha_gS_{k,g}$ with $\alpha_g\ge0$ and
$\sum_g\alpha_g\le\theta$. Since $gS_{k,g}\le Ps_k$ (and $S_{k,P}=s_k$), it is at most $P\theta s_k$. The bound
is linear in $(\alpha_g)$, so the code evaluates it exactly at every vertex $\alpha=\theta e_g$ of this simplex and
takes the smallest value. Since in every class the coefficient of $\alpha_g$ in $\mathcal Q_k$ is at most that of $\alpha_P$ (and $\mathcal Q_k$ enters~\eqref{eq:low} with a negative sign), the
minimum is at $g=P$, as it is in every run; the other vertices are a consistency check.

We bound $R_0(b)$ from above with Eriksson's decomposition~\cite{Eriksson}: products of primes below $X=3\cdot10^7$
of order at most $300$ (exact lcm dynamic program up to $3\cdot10^6$, with a bound for the stopped branches), one prime of larger order, two or more such
primes, and an analytic tail for primes $\ge X$ that uses Rosser--Schoenfeld~\cite[Theorem~8]{RS62},
Montgomery--Vaughan~\cite{MV73} and a bound for $\sum\varphi(t)/t$ over intervals. The initial product
$M_{\rm cop}(X)=\prod_{3\le p<X,\,p\nmid b}(1+f(p))$ depends on $b$. Once this product is supplied, the only
additional base-dependent estimate in the tail counts large primes of a given order $t$. Such a prime divides $\Phi_t(b)$ because it divides
$b^t-1=\prod_{d\mid t}\Phi_d(b)$ and none of the $b^d-1$ with $d<t$. As $0<\Phi_t(b)\le(b+1)^{\varphi(t)}$ (each of
the $\varphi(t)$ factors $|b-\zeta|$ is at most $b+1$), fewer than $\varphi(t)\log(b+1)/\log Y$ primes of order $t$
exceed $Y>1$. For $b=2$ the sharper $\Phi_t(2)<2^{\varphi(t)+2}$ is used. Rounded up to six decimals,
\begin{gather*}
R_0(3)<1.232886,\quad R_0(5)<1.744151,\quad R_0(6)<1.585252,\\ R_0(7)<2.346304,\quad R_0(10)<2.342565;
\end{gather*}
the runs use the exact binary fractions of the data files.

\subsection{The moduli}
We take $l$ to be a product of primes $q\nmid b$ with $\ord_qb\mid120$ and evaluate~\eqref{eq:low} exactly over
all classes $k\bmod l$ with our Rust enumerator of Tomar's Proposition~4.2 in base $b$ (patterns $U_k$ up to
rotation, exact integer sums, rational evaluation).

\begin{table}[ht]
\caption{Lower-bound runs.}\label{tab:low}
\begin{tabular}{@{}rlrl@{}}
\toprule
$b$ & $l$ & $P$ & $\underline d(A_b)\ge$ \\
\midrule
$3$ & $5\cdot7\cdot11\cdot13\cdot31\cdot41\cdot61\cdot73$ & $120$ & \LoThree \\
$5$ & $3\cdot7\cdot11\cdot13\cdot31\cdot41\cdot61\cdot71$ & $60$ & \LoFive \\
$6$ & $5\cdot7\cdot11\cdot13\cdot31\cdot37\cdot43\cdot101$ & $60$ & \LoSix \\
$7$ & $3\cdot5\cdot11\cdot13\cdot19\cdot31\cdot41\cdot43$ & $120$ & \LoSeven \\
$10$ & $3\cdot7\cdot11\cdot13\cdot31\cdot37\cdot41\cdot101$ & $60$ & \LoTen \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Comparison with Planitzer~\cite{Pla15}]\label{rem:pla}
Planitzer takes $l=b^m-1$ ($m=12$ for $b=3$, $m=6$ for $b=5,6,7,10$). He states in his thesis~\cite[p.~32]{Pla15}
that he follows the 2012 preprint of Elsholtz and Schlage-Puchta in taking $0.6601$ as an upper bound for $C_0$. After
normalization by $\varphi(l)$ the bound~\eqref{eq:low} depends only on the odd squarefree part $l'$ of $l$.
Indeed $U_k$ depends only on $k\bmod\operatorname{rad}(l)$. If $2\mid l$ then $b$ is odd, $U_k=\emptyset$ for odd
$k$, and for even $k$ the prime $2$ imposes no condition. So each $k'\bmod l'$ lies under exactly
$\varphi(l)/\varphi(l')$ classes $k\bmod l$ with $U_k=U_{k'}$, and both moments of each are those of $k'$ times
$\varphi(l')/\varphi(l)$. Here $l'$ is $5\cdot7\cdot13\cdot73$, $3\cdot7\cdot31$,
$5\cdot7\cdot31\cdot43$, $3\cdot19\cdot43$ and $3\cdot7\cdot11\cdot13\cdot37$. On the moduli for $b=3$ and $b=10$ our own
evaluation gives $0.0736779$ and $0.0557816$. We also reconstructed his numerical procedure from the program
listing~\cite[Appendix]{Pla15}, with his upper bounds for the singular-series sums~\cite[Tables~5.2--5.9]{Pla15}
and his $C_0=0.6601$:
\begin{center}
\begin{tabular}{@{}rccccc@{}}
\toprule
$b$ & $3$ & $5$ & $6$ & $7$ & $10$\\
\midrule
classes with $s_k=1$ & $0$ & $12$ & $48$ & $0$ & $1224$\\
as in the listing & $0.0735888$ & $0.0817021$ & $0.0571189$ & $0.0602978$ & $0.0568251$\\
with all pair terms & $0.0735888$ & $0.0793698$ & $0.0570216$ & $0.0602978$ & $0.0557802$\\
Table~5.1 & $0.073588$ & $0.081702$ & $0.057118$ & $0.060297$ & $0.056825$\\
\bottomrule
\end{tabular}
\end{center}
The classes are counted modulo the odd squarefree part (modulo $b^m-1$ there are $144$, $48$ and $11016$ for
$b=5,6,10$). The second row truncated to six decimals is Table~5.1. The listing (\texttt{getDeltas}) credits a class with a
single surviving exponent residue its full first moment, with no second-moment term; for classes with $s_k\ge2$ it
includes the pairs $a\equiv a'\pmod m$, as his formula for $S^{(2)}$ does. Distinct exponents in one surviving
residue class can still give several representations, for example $78238=113+5^7=78233+5$ in the class
$118\bmod 651$, and similar examples exist for $b=6$ and $b=10$. We do not see a justification in the
second-moment argument for omitting these pairs, and we would be glad to learn of one. This concerns the derivation
and does not show that the printed density bounds are false. With $C_0<0.66016181584686958$ in place of $0.6601$
($0.6601$ is below $C_0$, so it is not a valid upper bound), the decreases in the third row range from
approximately $4.7\cdot10^{-6}$ to $6.1\cdot10^{-6}$. We claim improvements only over the printed values, for
$b=3,5,6,7$; for $b=10$ our bound is above the third row (all pair terms) but below the second row and the printed value. The replay script is part of
the code release (\texttt{planitzer\_replay.py}).
\end{remark}

\section{Checks}\label{sec:checks}
\begin{enumerate}[leftmargin=*]
\item \emph{Profile calculations.} Direct enumeration checks selected
  v1.4.0 groups at \(g=2,3,4,6,12\). We test the group of period 18
  at both 3 and 6. Smaller examples check CRT joins, the two-unit law and the
  paired calculation. The evaluator rejects ambiguous, missing or
  repeated orders. The replay checks all ten twelve-place upper estimates,
  both new columns rounded up to eight places, the historical columns,
  the controls, run parameters and ordered scalar comparisons.
  The separate witness check compares both complete tables.
\item \emph{Base $2$ in v1.4.0.} With $b=2$ the histogram program reproduced the published histogram of the certificate
  \texttt{c45-51} of~\cite{Sal26} and an internal control histogram byte for byte. On the same input the base-$b$
  and original base-$2$ lower-bound drivers agreed to all ten printed digits. The original driver is not included
  in v1.4.0.
\item \emph{Histograms.} Let \(\nu_0\) count base survivors modulo \(T_0\).
  For all five v1.4.0 histograms \texttt{check\_moments.py} verified
  the following identities independently of the dynamic program.
  \[
  \sum_a 1=M_0,\quad \sum_a\nu_0=T_0\varphi(M_0),\quad
  \sum_a\nu_0^2=T_0\sum_{c\bmod T_0}\prod_{q\in\mathcal P_0}(q-2+[\ord_qb\mid c]).
  \]
  An earlier version of \texttt{upper.rs} reproduced all five histograms
  byte for byte. Section~\ref{sec:inputs} describes
  the surviving evidence for the five histograms. The v1.4.0 README lists
  the SHA-256 digests of the five decompressed histograms. The v1.4.0 histogram
  program and \texttt{upper.rs} both agreed with direct enumeration
  over $a\bmod M$ on small prime sets for $b=2,3,5,6,7,10$, and the three dynamic-program modes agreed on shared inputs. Without units the evaluator
  of v1.4.0 agrees with the brute-force sum to $10^{-38}$ for every $b$. With units it lies above it.
\item \emph{Lower.} The enumerator agrees exactly with brute force on test moduli for $b=2,3,5,6,7,10$, including
  primes of order $1$. For each $b$ a direct partial sum of $R_0(b)$ (prime factors below $400$, lcm of orders at most
  $10^6$) lies below our upper bound. The analytic tail is enclosed a second time, in interval arithmetic (outward
  rounding, $60$ digits) on the same grid, whose points are exact binary rationals; the grid conditions of the tail
  lemmas are checked on the exact values, and the stored value lies above the upper end of the interval by
  about $3.02\cdot10^{-12}$ to $6.50\cdot10^{-12}$ (\texttt{check\_delta.py}).
\end{enumerate}

\section{Inputs}\label{sec:inputs}

\paragraph{Analytic inputs.}
We take the following as trusted, unchecked here. We use the prime number
theorem in fixed reduced progressions (including modulus one), CRT and
finite Jensen. For the lower bounds we use the prime-pair sieve
of~\cite{ESP18} with constant \(8\), the numerical upper bound
\(C_0<0.66016181584686958\) from~\cite{OEIS-twin}, Tomar's Lemma~3.2
and Proposition~4.2~\cite{Tomar}, and the decomposition of~\cite{Eriksson}
with Rosser--Schoenfeld~\cite{RS62} and Montgomery--Vaughan~\cite{MV73}.
Theorem~\ref{th:chain} derives the upper-density reduction and
recovers the unit averaging of~\cite{Giraudin-up,LaV26b} at \(g=\mathbf1\).
Section~\ref{sec:lower} derives the changes for general \(b\), including
the factor \(F_b\) of~\cite[\S5.1]{Pla15} and the cyclotomic estimate.
For the \(R_0(b)\) tail we recover the interval bound of~\cite{Eriksson}.
Over \(w\) consecutive positive integers,
\(\sum_t\varphi(t)/t\le\min\{w,c_{210}w+210\}\), where
\(c_{210}=\prod_{p\mid210}(1-p^{-2})\).
Keeping only factors \(1-1/p\) for \(p\mid\gcd(t,210)\) gives a majorant
bounded by one with period \(210\) and mean \(c_{210}\) by CRT.
The incomplete period contributes at most \(210\).

\paragraph{Lower certificates.}
We computed all \(R_0(b)\) bounds used here and verified them in v1.4.0.
We retain its moduli and exact fractions. Full verification regenerated
all six files and compared every field. Default verification trusts
\texttt{alpha\_up}, \texttt{stop\_up}, \texttt{beta\_up} and
\texttt{gamma\_up} for the finite sums. It checks the product, tails
and total by rational bounds and the tails again by intervals.
These inputs affect only the lower bounds.

\paragraph{Comparisons.}
We checked Planitzer's printed values against Table~5.1 of~\cite{Pla15}
and replayed the listing with his tabulated inputs in Remark~\ref{rem:pla}.
The original estimates in his tables are trusted, unchecked, for this
comparison alone. His lower bounds do not enter ours.
For LaVerdi~\cite{LaV26b} we used \texttt{alexanderlvdi/verified-results},
project 29, \texttt{paper.tex}, commit \texttt{fbfaaf3} (7 December
2026 UTC). We checked the caps in \S2, the profiles in \S3,
the averages in \S\S4.2--4.3 and the five ceilings in Table~1 against
that revision. Commit \texttt{14b3eae} changes only the paper's byline
from Baku Research Group to Alexander LaVerdi. His numerical
certificates are trusted, unchecked, for comparison only.

\paragraph{Base data and scalar remainder.}
We use \texttt{fortunto2/romanoff-c45} v1.4.0~\cite{PBKv1}, commit
\nolinkurl{4fc216bb5f85ec62a382ce26aa85c7b166eedfad}.
Under \texttt{certs/pbk/upper/certs/} each base supplies
\texttt{base.txt}, \texttt{dp\_args.txt}, the seed histogram,
settings, hashes and scalar output. The Rust replay regenerates
primes, orders and same-order units, checks group membership and CRT
joins, and compares SHA-256 hashes of prime lists, unit tables and
histograms. It rebuilds the group laws with
\texttt{romanoff::upper::run} in the version~2 file
\nolinkurl{rs/romanoff/src/upper.rs}, pinned by \texttt{SHA256SUMS}.

For the scalar remainder the replay trusts the stored bins. Hashes,
moments and containment do not prove their counts. The v1.4.0 generator
reproduced all five histograms byte for byte. For the independent Rust
check reported in the v1.4.0 \texttt{certs/pbk/README.md}, only the first
eight hexadecimal digits of each histogram digest survive in an unpublished
log. We take that log as trusted, unchecked. All five prefixes match the
hashes we recomputed on the decompressed files and checked against
\texttt{SHA256SUMS}. The profile replay does not regenerate the bins.

\paragraph{Controls.}
The scalar controls use hash-checked \(K=17\) atoms from the release
convolution. We reproduced the released evaluations with
\texttt{upb.py} and checked their ceilings against \texttt{pbk-expected.json}.
The binary control uses the profile modulo four of~\cite[\S2.2]{C45paper}
and the certificate of~\cite{Sal26}. We verified the seed hash and
recombined the binary64 parts of \texttt{vec\_400} in
\texttt{certs/c45-51-profile/result.json} exactly as
\(141020067608644857/2^{58}\). The cells and their rounding are
trusted, unchecked. Neither these parts nor the scalar control atoms
enter the ten new evaluations.

\section*{Data and code}
The lower-bound certificates, original scalar evaluations and base
histograms are available at
\url{https://github.com/fortunto2/romanoff-c45/tree/v1.4.0/certs/pbk}.
From that release's root, unset \texttt{UPPER\_BASES} and run
\verb|bash certs/pbk/verify.sh --full| to regenerate the five
histograms, all six \(R_0(b)\) files and the seven lower-bound runs.
This also checks the tails and replays Remark~\ref{rem:pla}.

The profile certificates and evaluator are those of version 2, at
\url{https://github.com/fortunto2/romanoff-c45/tree/v1.5.0/certs/pbk-v2}.
From that directory, run the following command with the path to a
clean checkout of the earlier release.
\begin{verbatim}
bash rs/replay.sh /path/to/romanoff-c45-v1.4.0
\end{verbatim}
The script checks the controls and witnesses before evaluating the
ten profile bounds.

\section*{Use of AI}
Under the author's direction, Claude Code (Anthropic) helped design,
code and run the computations and checks. GPT-6.3 Astra (OpenAI) via
Codex helped develop the profile argument, write the evaluator, fix
the verifier and generator and draft this revision. Separate Claude
and GPT agents reviewed the derivation and code. The author takes
responsibility for the content.

\section*{Acknowledgements}
We thank A.~LaVerdi and S.~Planitzer, whose work this note builds on and compares with, and T.~S.~Tomar, whose formulation of the
lower-bound method we adapt.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{ESP18}
Christian Elsholtz and Jan-Christoph Schlage-Puchta, \emph{On {R}omanov's
  constant}, Mathematische Zeitschrift \textbf{288} (2018), no.~3--4, 713--724,
  Published online 23 May 2017.

\bibitem{Erd50}
Paul Erd{\H{o}}s, \emph{On integers of the form {$2^k+p$} and some related
  problems}, Summa Brasiliensis Mathematicae \textbf{2} (1950), 113--123,
  zbMATH 0041.36808; no DOI.

\bibitem{Eriksson}
Lluis Eriksson, \emph{Refuting {P}intz's {$R_0$} upper bound and new certified
  lower bounds for {R}omanoff's constant via exact conditional moment
  contraction}, AIRR preprint ARR-2026-67SVA6J4588YQS5T, v1, December 2026,
  \url{https://airr.science/papers/ARR-2026-67SVA6J4588YQS5T/}. Deposited
  2026-12-11; has not completed AIRR screening, not peer reviewed. Code:
  \url{https://github.com/lluiseriksson/romanoff-lower-bound-c45}.

\bibitem{HR06}
Laurent Habsieger and Xavier-Fran{\c{c}}ois Roblot, \emph{On integers of the
  form {$p+2^k$}}, Acta Arithmetica \textbf{122} (2006), no.~1, 45--50.

\bibitem{LaV26b}
Alexander LaVerdi, \emph{Generalized {R}omanoff multi-base upper bounds ($b =
  2, 3, 5, 6, 7, 10$)}, GitHub repository
  \texttt{alexanderlvdi/verified-results}, directory
  \texttt{29-generalized-romanoff-multi-base}, December 2026, Commit fbfaaf3b,
  2026-12-07,
  \url{https://github.com/alexanderlvdi/verified-results/tree/fbfaaf3b7cd3bfb419db6e7885b531a00d528b8b/29-generalized-romanoff-multi-base};
  title from the directory README. The repository was no longer available on 24
  December 2026.

\bibitem{LaV26}
\bysame, \emph{Upper bound {$C_{45} < 0.48935468$} via a 21,270-prime
  translation-orbit generalized {J}ensen obstruction certificate}, GitHub
  repository \texttt{alexanderlvdi/verified-results}, directory
  \texttt{23-romanoff-constant-c45}, December 2026, Commit fbfaaf3b,
  2026-12-07. Title as given in the reference list of the Tao page. The
  repository was no longer available on 24 December 2026.

\bibitem{MP15}
Manfred~G. Madritsch and Stefan Planitzer, \emph{Romanov's theorem in number
  fields}, arXiv:1512.04869v2, 2018.

\bibitem{MV73}
H.~L. Montgomery and R.~C. Vaughan, \emph{The large sieve}, Mathematika
  \textbf{20} (1973), no.~2, 119--134.

\bibitem{Giraudin-up}
David Niedbala~Giraudin, \emph{An upper bound 0.4893562 for the upper density
  of the integers {$p+2^k$}}, Hexagon preprint 2611.00570v1, November 2026,
  Published 2026-11-18. Declared primarily AI-generated, no human review. Not
  peer reviewed.

\bibitem{OEIS-twin}
{OEIS Foundation Inc.}, \emph{Decimal expansion of the twin prime constant
  {$C_2$}}, The On-Line Encyclopedia of Integer Sequences, entry A005597,
  \url{https://oeis.org/A005597}.

\bibitem{Pin06}
J{\'a}nos Pintz, \emph{A note on {R}omanov's constant}, Acta Mathematica
  Hungarica \textbf{112} (2006), no.~1--2, 1--14.

\bibitem{Pla15}
Stefan Planitzer, \emph{On integers of the form {$p+g^n$}}, Master's thesis,
  Technische Universit{\"a}t Graz, March 2015, Supervisor C. Elsholtz.
  doi:10.3217/kydpy-6rg98. Table 5.1 gives lower bounds for the lower density,
  $g=3,\dots,18$.

\bibitem{Rom34}
N.~P. Romanoff, \emph{{\"U}ber einige {S{\"a}tze} der additiven
  {Zahlentheorie}}, Mathematische Annalen \textbf{109} (1934), no.~1, 668--678,
  zbMATH 0009.00801; JFM 60.0131.03.

\bibitem{RS62}
J.~Barkley Rosser and Lowell Schoenfeld, \emph{Approximate formulas for some
  functions of prime numbers}, Illinois Journal of Mathematics \textbf{6}
  (1962), no.~1, 64--94.

\bibitem{Sal26}
Rustam Salavatov, \emph{{$C_{45} < 0.48926165$}: averaged units with the exact
  base profile mod 4}, Zenodo software, concept DOI 10.5281/zenodo.24796676;
  v1.2.0 DOI 10.5281/zenodo.25157165, December 2026, v1.0.0 2026-12-03
  (10.5281/zenodo.24796677, bound 0.489481743486002); v1.1.0 2026-12-05
  (10.5281/zenodo.24860395); v1.2.0 2026-12-13.

\bibitem{C45paper}
\bysame, \emph{Romanoff's constant: new upper and lower bounds and a rigorous
  enclosure of {$R_0$}}, Zenodo, \url{https://doi.org/10.5281/zenodo.25206004},
  2026, Also hexagon:2612.02030, \url{https://hexagonmath.org/2612.02030}.
  Binary profile certificate in~\cite{Sal26}.

\bibitem{PBKv1}
\bysame, \emph{Upper and lower bounds for the density of the integers {$p+b^k$}
  for {$b=3,5,6,7,10$}}, \texttt{romanoff-c45} v1.4.0 certificate release
  (version 1 of the bounds), 2026, 14 December.
  \url{https://doi.org/10.5281/zenodo.25184684}.
  \url{https://github.com/fortunto2/romanoff-c45/tree/v1.4.0/certs/pbk}.

\bibitem{Tao}
Terence Tao et~al., \emph{Optimization constants repository: {R}omanoff's
  constant ({$C_{45}$})},
  \url{https://teorth.github.io/optimizationproblems/constants/45a.html};
  source \url{https://github.com/teorth/optimizationproblems}, 2026, Accessed
  2026-12-14. Entry 45a lists upper bound $0.48926165$ (S2026c) and lower-bound
  cell \mbox{0.107648 (0.11140885*)} after PR~\#804.

\bibitem{Tomar}
Tejasvi~Singh Tomar, \emph{New lower bounds for {R}omanoff's constant}, Hexagon
  preprint 2611.00472v2, November 2026, Published 2026-11-15, v2 2026-11-29.
  Also at Zenodo, \url{https://doi.org/10.5281/zenodo.24644760}. Not peer
  reviewed.

\end{thebibliography}
\end{document}